\documentclass[11pt,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,txfonts,microtype,indentfirst,needspace}
\usepackage[paper=a4paper,textwidth=15cm,textheight=23.6cm,centering]{geometry}
\usepackage[hyperfootnotes=false,colorlinks=true,linkcolor=blue,
citecolor=blue,urlcolor=blue,linktoc=all]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\T}{\mathbb T}
\newcommand{\R}{\mathbb R}

\newcommand{\Z}{\mathbb Z}
\newcommand{\supp}{\operatorname{supp}}

\newcommand{\E}{\mathbb E}

\newcommand{\N}{\mathbb N}

\newcommand{\seq}{\mathcal S}
\newcommand{\Tr}{\mathrm{Tr}}
\newcommand{\dist}{\operatorname{dist}}

\newcommand{\hdim}{\dim_{\mathrm H}}
\newcommand{\pdim}{\dim_{\mathrm P}}
\newcommand{\bdim}{\overline{\dim}_{\mathrm B}}
\allowdisplaybreaks[1]
\hypersetup{pdftitle={The descriptive complexity of rigidity for irrational rotations},pdfauthor={Ziming Wang}}
\title{The descriptive complexity of rigidity\\[2pt]for irrational rotations}
\makeatletter
\renewcommand{\@maketitle}{%
\begin{center}
\begin{minipage}{14cm}\centering
{\Large\bfseries\@title\par}
\end{minipage}\par
\medskip
{\large\begin{tabular}[t]{c}\@author\end{tabular}\par}
\end{center}}
\makeatother
\author{Ziming Wang\thanks{E-mail: \texttt{Zimingwang@bupt.edu.cn}.}}
\date{}
\begin{document}
\maketitle
\begingroup
\renewcommand{\thefootnote}{}
\footnotetext{2020 \textit{Mathematics Subject Classification}. Primary 37A30.
Secondary 03E15, 43A25, 54H11.\newline
\textit{Key words and phrases.} Rigidity sequences, irrational rotations, analytic sets, Hausdorff dimension.}
\endgroup
\begin{abstract}
The integer sequences along which some irrational circle rotation is rigid
form a complete analytic set. This answers Question~6.5 of Badea, Grivaux and
Matheron~\cite{BGM} in the negative. Completeness persists on a compact family
of subsequences of one rigid sequence, even when deletions are confined to an
arbitrarily sparse set and all members share a continuous rigidity probability.
For strictly increasing positive integers with $n_k\le k^p$ eventually,
$p>1$, the returning angles can have
Hausdorff dimension $1-1/p$, but their Hausdorff measure in this dimension
vanishes. We also answer Question~4.12 of the same authors in the negative
by constructing a nullpotent sequence with full-dimensional sets of approximate
returns and no rigidity probability except the point mass at zero.
\end{abstract}
\begingroup
\small
\linespread{0.94}\selectfont
\tableofcontents
\endgroup

\section{Introduction}
\subsection{Background and motivation}
Suppose that the powers $n_k$ of a circle rotation converge to the identity.
Can one recognize from the integers $n_k$ alone whether this is possible for
some irrational rotation? To formulate the question, let $\T=\R/\Z$,
$e(x)=\exp(2\pi i x)$ and let $\|x\|$ denote distance to the nearest integer.
An integer sequence $S=(n_k)_{k\ge1}$ determines the subgroup
$$
                   H(S)=\{x\in\T:\|n_kx\|\longrightarrow0\}.
$$
For rotation by $x$, the $n_k$th powers of the Koopman operator converge
strongly to the identity precisely when $x\in H(S)$. Indeed, the character
of frequency one gives necessity. Its integer powers give convergence on
all characters, and their linear span is dense in $L^2(\T)$.

One can instead seek a probability $\mu$ on $\T$ with
$$
       \widehat\mu(n_k)=\int_{\T} e(n_kx)\,d\mu(x)\longrightarrow1 .
$$
We call such a $\mu$ a rigidity probability for $S$. The identity
$\|e(n_k\cdot)-1\|_{L^2(\mu)}^2=2(1-\operatorname{Re}\widehat\mu(n_k))$
shows that this is a condition of convergence in mean square.
We call $S$ rigid if it has a continuous rigidity probability, where
continuous means atomless. For increasing positive integers this agrees
with rigidity for some nontrivial weakly mixing probability preserving
system \cite[Theorem~1.3]{BGM}.

Fayad and Kanigowski \cite{FK} constructed a rigid sequence along which
every irrational orbit is dense. Thus a continuous rigidity probability
may exist even when $H(S)$ has no irrational point. Badea, Grivaux and
Matheron \cite[Proposition~4.10]{BGM} proved that the class of rigid
sequences is $F_{\sigma\delta}$. In Question~6.5 they asked whether the
existence of an irrational point in $H(S)$ is Borel. We use the numbering
of their August 2019 manuscript throughout. We show that even after one
fixes a common continuous rigidity probability, the sequences admitting
an irrational returning angle can form a complete analytic set.

The distinction between a subgroup and its parameter is important here.
For a fixed $S$, the subgroup $H(S)$ is $F_{\sigma\delta}$ in the circle.
Dikranjan and Impieri \cite{DI} study the Borel complexity of such subgroups.
Leonetti \cite[Theorem~2.19]{Leo} proves in particular that a proper
uncountable characterized subgroup is $F_{\sigma\delta}$-complete.
Our variable is $S$, and we must project away the angle after excluding
the torsion points. Kaufman's theorem \cite{Kau} concerns a related
existence problem for continuous complex measures with Fourier coefficients
bounded away from zero on a given set of integers. In the family constructed
below, the same probability has Fourier coefficients tending to one along
every member, yet the projection in the rotation problem is non-Borel.

A second question concerns the size of the approximate return sets
\begin{equation}\label{gamma}
 \Gamma_\epsilon(S)=
 \{x\in\T:\limsup_{k\to\infty}|e(n_kx)-1|<\epsilon\},
 \quad\epsilon>0 .
\end{equation}
If every $\Gamma_\epsilon(S)$ is dense, then $S$ is rigid
\cite[Corollary~4.4]{BGM}. Question~4.12 of the same paper asks whether
infinitude for every $\epsilon>0$ suffices. We first give a short counterexample
using consecutive pairs and then a second one in which all nontrivial
signed sums of bounded length escape to infinity along the tails.
In the latter example each $\Gamma_\epsilon(S)$ contains a compact set
of Hausdorff dimension one.
\subsection{Main results}
Equip $\Z^\N$ with the product topology, with $\Z$ discrete, and let
$\seq$ be the closed subspace of strictly increasing positive integer sequences.
We identify each element of $\seq$ with its range. An analytic subset of a
Polish space is a projection of a Borel set, equivalently a projection of a
closed set with an extra Baire space coordinate. For a Polish space $X$, a set $A\subseteq X$ is
\emph{complete analytic} if it is analytic and every analytic subset $B$
of Baire space has the form $f^{-1}(A)$ for a continuous map $f$ from
Baire space to $X$ \cite{Kec}. Such a set is non-Borel, since some analytic
sets are non-Borel and continuous preimages preserve Borel sets.

\begin{theorem}\label{main}
The set
$$
               \mathcal I=\{S\in\Z^\N:H(S)\text{ contains an irrational point}\}
$$
is complete analytic and hence non-Borel. This remains true relative to
$\seq$. More precisely, given any two functions $\omega,g:\N\to(0,\infty)$
tending to infinity, there are infinite sets $U\subset V\subset\N$ with
the following properties.
\begin{enumerate}
\item The increasing enumeration $(v_l)$ of $V\setminus U$ is infinite,
$v_{l+1}/v_l>g(l)$ and at least $g(l)$ elements of $U$ precede $v_l$.
\item There is a continuous probability $\mu$ such that
$\widehat\mu(n)\to1$ along $n\in V$. For every $x\in\supp\mu$,
\begin{equation}\label{escape}
                         \limsup_{n\to\infty,\ n\in U}\|nx\|=1/2 .
\end{equation}
\item Every $S=(n_k)$ with $U\subseteq S\subseteq V$ satisfies
$n_{k+1}-n_k\to\infty$, eventually $n_k\le k\omega(k)$, and
$H(S)\cap(\mathbb Q/\Z)=\{0\}$.
\item There is a compact family of such $S$ on which $\mathcal I$ is still
complete analytic. For every member of this family, either $H(S)=\{0\}$
or $H(S)$ contains a Cantor set of irrational points on which $\|n_kx\|\to0$
uniformly.
\end{enumerate}
\end{theorem}

For the next statement the growth condition in part (iii) is changed.
The optional terms remain arbitrarily sparse. For example, the choice
$\omega(k)=\log(2+k)$ in Theorem~\ref{main} forces $\hdim H(S)=0$,
since the upper bound below then applies for every $p>1$.
We write $\hdim$, $\pdim$ and $\bdim$ for Hausdorff, packing and upper
box dimension, respectively.

\begin{theorem}\label{dimension}
Fix $0<\alpha\le1$ and $g(l)\to\infty$. The conclusions of
Theorem~\ref{main} hold with the bound $n_k\le k\omega(k)$ replaced by
$$
 \begin{cases}
 n_k\le k^{1/(1-\alpha)}\ \text{eventually},&0<\alpha<1,\\
 \log n_k=o(k),&\alpha=1 .
 \end{cases}
$$
The Cantor set in part (iv) can be taken to have Hausdorff dimension
$\alpha$, and the common probability in part (ii) can be chosen so that
$\mu(I)\le C_s |I|^s$ on arcs $I$ for every $0<s<\alpha$.
For $0<\alpha<1$, every increasing sequence satisfying the stated bound has
$\pdim H(S)\le\alpha$, and each of its rigidity probabilities gives full
measure to a set of Hausdorff dimension at most $\alpha$. In fact the $\alpha$-dimensional
Hausdorff measure vanishes both on $H(S)$ and on a suitable set of full
measure for each such probability.
\end{theorem}

The Hausdorff upper bound for returning angles already follows from the
classical bound for failure of uniform distribution surveyed in
\cite[p.~2]{BBKK}. Berend, Boshernitzan, Kolesnik and Kumar
\cite[Theorem~2.3]{BBKK} also realized any prescribed Hausdorff dimension
for $H(S)$. Here we attain the dimension at the stated growth rate inside
the reduction, with no nonzero rational points and with one rigidity
probability for the whole family.

The construction uses integer labels on a forest. Convergence along short
lists of multiples forces the labels to satisfy exact conservation equations
at all sufficiently late vertices. Any nonzero label then yields a path.
An additional test at each root excludes rational points and forces infinitely
many nonzero labels for any nonzero returning angle. To obtain the common
measure we send the root labels down auxiliary rays and stop them at random
positions. Each individual path violates infinitely many tests, while the
probability of violating any given late test tends to zero.

A sequence is \emph{nullpotent} if it converges to zero for some Hausdorff
group topology on $\Z$. A subset of $\Z$ is Kazhdan if there is an
$\epsilon>0$ such that any unitary operator $W$ on a separable Hilbert space
with a unit vector $v$ satisfying $\sup_{n\in S}\|W^n v-v\|<\epsilon$ admits
a nonzero fixed vector.

\begin{theorem}\label{near}
For each $\omega(k)\to\infty$ there is a nullpotent, non-Kazhdan sequence
$S\in\seq$ starting with $1$ such that $\log n_k=o(k)$ and
$n_{k+1}/n_k\le\omega(k)$ eventually. For every $\epsilon>0$ there is a
compact set $K\subset\T$ of Hausdorff dimension one such that
\begin{equation}\label{approx}
       \sup_{k\ge1,\ x\in K}|e(n_kx)-1|<\epsilon,\quad
        |e(n_kx)-1|\longrightarrow |e(x)-1|\quad\text{uniformly on }K .
\end{equation}
For every probability $\tau$ on $\T$,
\begin{equation}\label{negative}
 \limsup_{k\to\infty}(1-\operatorname{Re}\widehat\tau(n_k))
          \ge \int_{\T}\min\{1-\cos(2\pi x),1\}\,d\tau(x).
\end{equation}
In particular, the only rigidity probability for $S$ is $\delta_0$.
\end{theorem}

The approximate returns in \eqref{approx} are uniform for a fixed
precision. The compact set may depend on $\epsilon$. By \eqref{negative}
the exact return subgroup is trivial, since a point mass at any of its
elements would be a rigidity probability. Badea, Grivaux and Matheron
\cite[Theorem~3.16]{BGM} constructed random nullpotent sequences that
are Kazhdan. Here the full-dimensional sets in \eqref{approx} force the
opposite Kazhdan behavior.

The growth restrictions distinguish the two constructions.
For an increasing sequence with bounded successive ratios, even
$\Gamma_\epsilon(S)$ is countable when $\epsilon$ is small enough.
We include the short interval argument in Section~\ref{nearproof}.
The countability of $H(S)$ in this case is classical \cite{ET}.

\subsection{Organization}
Section~\ref{code} gives the tests and recovers a branch from any nonzero
returning angle. Section~\ref{paths} constructs returning angles and the
common rigidity probability. Section~\ref{growth} proves the sparse deletion
and growth assertions. Section~\ref{dimproof} proves Theorem~\ref{dimension}.
Section~\ref{nearproof} concerns approximate returns.

\subsection{Notation}
We use the following conventions.
\begin{itemize}
\item $\N=\{1,2,\ldots\}$, $\N_0=\N\cup\{0\}$. The length of a word $s$
is $|s|$ and the number of its digits equal to one is $\#_1s$.
\item $[s]$ is the cylinder of infinite words beginning with $s$, and $z|_q$
denotes the first $q$ letters of $z$. All word spaces have the product topology.
\item Circle length is normalized to one. A Cantor set is a space homeomorphic to
$\{0,1\}^\N$. We use $A\lesssim_s B$ for $A\le C_sB$, and logarithms of
cardinalities and bases are taken to base two.
\end{itemize}

\section{Encoding a tree by integer tests}\label{code}
\subsection{The parameter space}
A tree $T$ on $\N_0$ is a set of finite words closed under initial segments.
The space $\Tr$ of trees, including the empty tree, is a closed subspace of the
product of copies of $\{0,1\}$ indexed by all finite words, hence compact.
A branch is an infinite word with all initial segments in $T$.

We recall the reduction to the set of trees with a branch.
If $A\subseteq\N_0^\N$ is analytic, take a closed
$F\subseteq\N_0^\N\times\N_0^\N$ whose projection is $A$. For each $z$ define
$$
       T_z=\{s:([z|_{|s|}]\times[s])\cap F\ne\varnothing\}.
$$
Each coordinate of $T_z$ depends on finitely many digits of $z$.
If $y$ is a branch, then for each $q$ some $(z_q,y_q)\in F$ agrees with
$(z,y)$ through the first $q$ places of both coordinates. This sequence
converges to $(z,y)$, so closedness gives $(z,y)\in F$. The reverse
implication follows by taking $(z_q,y_q)=(z,y)$. A continuous map $T\mapsto S_T$ satisfying
\begin{equation}\label{reduction}
     S_T\in\mathcal I\quad\Longleftrightarrow\quad
                       T\text{ has a branch}
\end{equation}
will therefore give the desired lower bound. For the upper bound,
$x\in H(S)$ is expressed by the Borel relation
$$
         \bigcap_{m\ge1}\bigcup_{K\ge1}\bigcap_{k\ge K}
                     \{(S,x):\|n_kx\|\le1/m\}.
$$
Intersecting with the condition that $x$ be irrational and projecting
proves analyticity, also on every compact subspace of $\seq$.

Encode $q\in\N_0$ by the binary word $0^q1$. For a finite binary word $s$
read the lengths of its runs of zeros ending at successive ones, ignoring
the final incomplete run. Denote the resulting word by $u(s)$.
Set $D(T)=\{s:u(s)\in T\}$. Each membership test is clopen in $T$.
An infinite binary path in $D(T)$ with infinitely many ones is equivalent,
by decoding, to a branch of $T$. The qualification on the number of
ones cannot be dropped. An infinite string of zeros after a finite code
tests only one final node of $T$. We arrange the weights below so that
no nonzero integer label can persist along such a path.

\subsection{The forest and the bases}
Each component will serve two purposes. A genuine branch carries digits
of an irrational returning angle indefinitely. On a separate ray, a digit
travels only a random finite distance. These finite paths give the same
continuous rigidity measure for every choice of the tree.

For each $i\ge1$ take a root $\mathsf r_i$ with two children. One is the empty
word of a full binary tree, the other the first vertex of an infinite ray.
These trees and rays are disjoint. In each binary tree a vertex $s$ is
forbidden when $s\notin D(T)$. All vertices are kept, including the
forbidden ones. Enumerate the forest by $j\in\N$, with parents preceding
children and the roots in their natural order. Let $j(i)$ be the index of
$\mathsf r_i$, and let $C(j)$ be the set of child indices of $j$.
For example, order by the component number plus the distance to its root,
breaking ties by a fixed order.

Let $H_i$ be positive integers and $M_i\ge2$ integers satisfying
\begin{equation}\label{choices}
 iM_i\le H_i,\quad iM_i/H_i\longrightarrow0 .
\end{equation}
Give each vertex in component $i$ height $h_j=H_i h'_j$, where $h'_j=1$
at the root and on the ray, and $h'_j=1+\#_1s$ at the binary vertex $s$.
Define
$$
        D_j=4\left(h_j+\sum_{l\in C(j)}h_l\right).
$$
In particular $D_j\le20h_j$, and $h_j\le h_l\le2h_j$ for each child $l$.
Choose a positive integer $b_j$ divisible by $j!$, $i$, $h_j$, $D_j$ and
$D_{\operatorname{par}(j)}$ if the parent exists. Require also
\begin{equation}\label{base}
     b_j\ge100(j+1)^2 h_j,\quad B_1=1,\quad B_{j+1}=b_j B_j .
\end{equation}
All these choices are independent of $T$.

\subsection{Tests and integer labels}
Let $U_0$ be the union of the following finite rows.
\begin{enumerate}
\item For every $j$ include $tB_j$ for $1\le t\le m_j=b_j/h_j$.
\item For every $j$ include $tF_j$ for $1\le t\le D_j$, where
\begin{equation}\label{flow}
               F_j=\frac{\sum_{l\in C(j)}B_{l+1}-B_{j+1}}{D_j}.
\end{equation}
\item For each root $j=j(i)$ include $B_{j+1}/i-1$.
\end{enumerate}
For each forbidden vertex include also the row
\begin{equation}\label{forbid}
              tB_{j+1}/D_j,\quad 1\le t\le D_j .
\end{equation}
We denote the resulting union by $S_T^0$. Unions are always enumerated in
increasing order without repetitions. These are positive integers. Indeed,
$D_j$ divides $b_j$ and each $b_l$ with $l\in C(j)$, and
$b_l\ge 2D_j$ by \eqref{base}. Thus $F_j\ge B_{j+1}$. In every type of row
the least term tends to infinity with $j$. For example, in \eqref{forbid}
the first multiplier is at least $5(j+1)^2 B_j$, and the first root test
in component $i$ is at least $B_{j(i)}-1$. Thus convergence along the
increasing union is equivalent to convergence of the maximum error in
each successive row. Repeated values between rows do not affect the test.

Fix $x\in H(S_T^0)$. Let $u_j\in[-1/2,1/2)$ represent $B_jx$, and define
\begin{equation}\label{digit}
                    a_j=b_j u_j-u_{j+1}\in\Z .
\end{equation}
In particular $u_j\to0$. If $\max_{1\le t\le m}\|ty\|\le\epsilon<1/4$,
then $m\|y\|\le\epsilon$. In fact the nearest representatives $w_t$ satisfy
$w_t-w_{t-1}-w_1=0$ since this integer has modulus at most $3\epsilon$.
For the first row we can take
$\epsilon=\max_{1\le t\le m_j}\|tB_jx\|$, which tends to zero.
Thus $m_j|u_j|\to0$. As $|a_j|/h_j\le m_j|u_j|+|u_{j+1}|/h_j$, we get
\begin{equation}\label{small}
                        |a_j|/h_j\longrightarrow0 .
\end{equation}
Write $B_jx=N_j+u_j$ for a real lift of $x$, where $N_j\in\Z$.
For any divisor $D$ of $b_j$,
$$
 (B_{j+1}/D)x=(b_j/D)N_j+(a_j+u_{j+1})/D
 \equiv (a_j+u_{j+1})/D\pmod1 .
$$
At vertex $j$ we use this identity with $D=D_j$ both for $j$ and
for each $l\in C(j)$. This is why the base at a child incorporates
the divisor attached to its parent.

Applying the multiple estimate to \eqref{flow} gives $D_j\|F_j x\|\to0$.
It follows that
$$
 \dist\left(\sum_{l\in C(j)}a_l-a_j,D_j\Z\right)
 \le D_j\|F_jx\|+\sum_{l\in C(j)}|u_{l+1}|+|u_{j+1}|\to0.
$$
The distance is integer valued, hence eventually zero. The integer
inside has absolute value at most
$$
 \sup_{i\ge j}\frac{|a_i|}{h_i}
 \left(h_j+\sum_{l\in C(j)}h_l\right)=o(D_j)
$$
by \eqref{small}, so this multiple of $D_j$ is zero. At each forbidden
vertex, the multiple estimate applied to \eqref{forbid} gives
$$
 \dist(a_j,D_j\Z)\le D_j\|(B_{j+1}/D_j)x\|+|u_{j+1}|\longrightarrow0 .
$$
Here too $a_j=o(D_j)$, so $a_j$ eventually vanishes at the forbidden
vertices. We conclude that outside a finite initial segment,
\begin{equation}\label{conserve}
        a_j=\sum_{l\in C(j)}a_l,\quad
        a_j=0\quad\text{if the vertex is forbidden}.
\end{equation}

Suppose some label after the last exceptional vertex is nonzero.
By \eqref{conserve} it has a nonzero child. The child has larger index,
so the argument continues indefinitely within the same component $i$.
The nonzero labels have modulus at least one. By \eqref{small} the heights
along this path tend to infinity, ruling out the ray, where all heights
equal $H_i$. On the binary tree the heights equal $H_i(1+\#_1s)$.
The path must therefore contain infinitely many ones. Every sufficiently
long prefix lies in $D(T)$ by the second equation in \eqref{conserve},
and closure under initial segments gives the remaining prefixes.
The successive completed runs of zeros now define a branch of $T$.

If no such path exists, the labels are eventually zero. Equation \eqref{digit}
then forces $u_j=0$ for all large $j$ by iteration, since $|u_l|\le1/2$ and
the products of successive bases tend to infinity. Thus $x$ is rational.
For a rational point of denominator $q$, every sufficiently late root satisfies
$q\mid B_{j(i)}$ and $i\mid b_{j(i)}$. Its third test has value $-x$ modulo one.
Consequently $H(U_0)$ contains no nonzero rational point, and
$H(S_T^0)=\{0\}$ if $T$ has no branch.

\section{Returning angles and a common rigidity probability}\label{paths}
\subsection{The expansion along a branch}
Suppose $T$ has a branch. Use its binary encoding to choose a path starting
with the empty word in each binary tree. We shall assign nonnegative digits
$a_j$ in increasing index order. At root $j=j(i)$ set
\begin{equation}\label{source}
       X_j=\sum_{l<j}\frac{a_l}{B_{l+1}},\quad
       A_i=1+\lfloor i X_j\rfloor+iZ_i,\quad
       0\le Z_i<M_i,\quad Z_i\in\Z .
\end{equation}
Assign $A_i$ to the root and to every vertex of the chosen path in its
component. Give all other vertices digit zero. Define
\begin{equation}\label{expansion}
                     x=\sum_{j\ge1}\frac{a_j}{B_{j+1}} .
\end{equation}
The same symbol $X_j$ will denote the partial sum for any vertex.

For digits with $0\le a_l\le h_l$, every finite tail starting at $j$ satisfies
\begin{equation}\label{tail}
 0\le B_j\sum_{l\ge j}\frac{a_l}{B_{l+1}}
 \le\sum_{l\ge j}\frac{B_j}{B_l}\frac1{100(l+1)^2}
 \le \frac2{100(j+1)^2},
\end{equation}
with the same bounds for the infinite tail. In particular all partial sums
are less than $1/4$. Induction using \eqref{source} gives
$1\le A_i\le iM_i\le H_i$, which justifies the bounds. Each earlier
denominator divides $B_j$, so $u_j=B_j(x-X_j)$ is the nearest representative
of $B_jx$ and the digits are recovered by \eqref{digit}.
The map from the product of the finite alphabets of $Z_i$ to $x$ is continuous
by \eqref{tail}, and injective by recovery of the digits and \eqref{source}.
Its image is a Cantor set $K_T$. None of its points is rational, since a rational
point would have eventually zero digits and every root is nonzero.

We verify convergence uniformly on $K_T$. For the first row,
\begin{equation}\label{precision}
                m_j|u_j|\le (a_j+|u_{j+1}|)/h_j\longrightarrow0 .
\end{equation}
Indeed, $a_j/h_j\le iM_i/H_i$ is small in every sufficiently late component.
In each of the finitely many earlier components it tends to zero since the
path has infinitely many ones. The other digits vanish. This argument is
uniform over the choices of $Z_i$.
The conservation equation holds at every vertex and all forbidden digits vanish.
The second row and \eqref{forbid} thus give errors at most
$|u_{j+1}|+\sum_{l\in C(j)}|u_{l+1}|$.
At the roots we have
\begin{equation}\label{rootest}
 \|(B_{j+1}/i-1)x\|
 \le 1/i+|X_j-x|+|u_{j+1}|/i .
\end{equation}
Indeed, modulo one the expression before taking distance is
$$
 \frac{1+\lfloor iX_j\rfloor-iX_j}{i}+(X_j-x)+\frac{u_{j+1}}{i},
$$
since the free digit contributes the integer $Z_i$. Equivalently, the
rounding in \eqref{source} absorbs the earlier digits up to $1/i$.
All three bounds vanish uniformly.

\subsection{Stopping on the rays}
We now use the same roots but send the digits down the rays.
Take independent random variables $Z_i$ uniform on
$\{0,\ldots,M_i-1\}$ and $J_i$ uniform on $\{1,\ldots,i\}$, with all
coordinates independent. Use \eqref{source} and copy $A_i$ to the first
$J_i$ vertices of the ray in component $i$. Every binary vertex and all
remaining ray vertices have digit zero. Let $\mu$ be the law of
\eqref{expansion}. The bounds \eqref{tail} and \eqref{rootest} still hold.
The product space of choices is compact, the coding is continuous, and its
image equals $\supp\mu$ since each nonempty cylinder has positive probability.
Each point determines all $Z_i$, so $\mu$ has no atoms.

Equation \eqref{precision} holds uniformly, since in each fixed component
the nonzero positions now belong to a fixed finite set.
The forbidden tests are small even if imposed at every binary vertex.
Only the conservation rows require a probabilistic estimate.
In component $i$ the sole violation is the last occupied ray vertex. A fixed
vertex has probability at most $1/i$ of being that vertex. For each fixed $i$
only finitely many vertices can be violations, so these probabilities tend to
zero with the vertex index. Off the event of violation, the whole row has
error bounded by the sum of the at most three tails in the preceding subsection.
On that event $|e(tF_jx)-1|\le2$. If $p_j$ denotes the probability of a violation at $j$, then
\eqref{tail} bounds each of the three possible remainder terms by
$2/(100(j+1)^2)$. Consequently
$$
 \max_{1\le t\le D_j}\int|e(tF_jx)-1|^2\,d\mu(x)
 \le 4p_j+\left(\frac{12\pi}{100(j+1)^2}\right)^2\longrightarrow0 .
$$
This proves rigidity along the union of all the possible tests.

On the other hand, fix any point of the support. At the last occupied ray
vertex $j$ of component $i$ the conservation error in the digits is $-A_i$.
Take $t$ nearest to $D_j/(2A_i)$. Since $D_j=8H_i$ and $1\le A_i\le H_i$,
this choice satisfies $1\le t\le D_j$. We obtain
$$
 \|tF_jx\|\ge\frac12-\frac{A_i}{2D_j}
                -|u_{j+1}|-\sum_{l\in C(j)}|u_{l+1}|\longrightarrow\frac12 .
$$
Here we used \eqref{choices}. This proves \eqref{escape} already on $U_0$.
The choice of $t$ depends on the point. Thus a large error occurs
infinitely often for every individual point of the support, although
its probability at each prescribed late test tends to zero.

\section{Sparse deletions and slow growth}\label{growth}
\subsection{Moving the optional tests}
Let $U$ contain $U_0$ and any additional common tests specified below.
The only properties required of the additional tests are rigidity for $\mu$
and uniform convergence on each $K_T$ when $T$ has a branch.
List all potentially forbidden tests in \eqref{forbid}, in order of vertex
index and then of multiplier, as $z_l$, retaining the associated vertex.
They tend to infinity. Replace $g$ by a nondecreasing majorant at least two.
Choose $p_l$ strictly increasing so that, with $w_0=1$,
\begin{equation}\label{move}
 w_l=B_{p_l}+z_l>g(l)w_{l-1},\quad
                   |U\cap[1,B_{p_l})|\ge g(l).
\end{equation}
This only uses that $B_j\to\infty$ and $U$ is infinite.
Set
$$
 V=U\cup\{w_l:l\ge1\},\quad
 S_T=U\cup\{w_l:\text{the vertex associated to }z_l\text{ is forbidden}\}.
$$
For $x\in H(U)$ the inclusion $B_{p_l}\in U_0$ gives
$$
 \left|\|w_lx\|-\|z_lx\|\right|\le\|B_{p_l}x\|\longrightarrow0 .
$$
The equivalence of convergence holds on every sublist, including those
terms for which $w_l$ happens to belong to $U$. In particular,
$H(S_T)=H(U)\cap H(S_T^0)$.
The estimates in Section~\ref{paths} therefore apply to $S_T$, by the triangle
inequality on the circle for the paths and in $L^2(\mu)$ for the rays. We
obtain \eqref{reduction}, with the trivial subgroup for trees without a branch
and a uniformly returning Cantor set otherwise.

The full tree gives $U$, the empty tree $V$. Their subgroups differ,
and deleting finitely many terms cannot change a return subgroup.
Thus $V\setminus U$ is infinite. It is a subsequence of the $w_l$. If $v_l=w_{q_l}$, then $q_l\ge l$, so monotonicity of $g$ and
\eqref{move} give part (i) of Theorem~\ref{main}. Each possible output
contains $U$, so its first $k$ terms lie below or at the $k$th term of $U$.
Only finitely many optional tests can enter this interval, each determined
by a clopen condition. This proves continuity, hence compactness of the image
and complete analyticity relative to it.

For any $S$ between $U$ and $V$, the absence of nonzero torsion follows
from $U_0\subseteq S$. Its $k$th term is at least $k$, so convergence
of $\widehat\mu(n)$ to one along $V$ is uniform in these $S$.
The gaps in $V$ tend to infinity. Otherwise some fixed difference $d>0$
would occur arbitrarily far out, and by subtracting two characters tending
to one in $L^2(\mu)$ we would have $e(dx)=1$ almost everywhere. This contradicts
continuity of $\mu$. The gap conclusion passes to all the intermediate sequences.

\subsection{Increasing the number of common terms}
For Theorem~\ref{main} take $H_i=4(i+1)^2$ and $M_i=2$. Replace $\omega$ by
a nondecreasing minorant tending to infinity. When choosing $b_{j-1}$ for
$j\ge2$, impose the additional condition
\begin{equation}\label{slow}
              \omega(m_{j-1})\ge8B_{j-1}h_{j-1}h_j.
\end{equation}
The right side is already determined. In addition to $U_0$, include in $U$
the integers
$$
             tB_j+uB_{j-1},\quad 1\le t\le m_j,\quad 1\le u\le m_{j-1},
             \quad j\ge2.
$$
These tests inherit both convergence properties from the first row by the
triangle inequality. For a fixed $j$ they are distinct since
$m_{j-1}B_{j-1}\le B_j/4$.

Suppose $B_j\le n_k<B_{j+1}$ in any intermediate sequence.
Then $k\ge m_{j-1}$. If $n_k<2B_j$, this implies
$n_k/k\le2B_{j-1}h_{j-1}$. Otherwise let
$$
           s=\min\{m_j,\lfloor n_k/B_j\rfloor-1\}.
$$
For $y\ge2$ one has $\lfloor y\rfloor-1\ge y/3$.
Since $n_k<b_jB_j$, we have $s\ge n_k/(4h_jB_j)$.
Every pair in the preceding display of tests with $t\le s$ yields a
term at most $n_k$. Thus $k\ge s m_{j-1}$, whence
$n_k/k\le4h_j B_{j-1}h_{j-1}$. This and \eqref{slow} prove the growth bound
and finish the proof of Theorem~\ref{main}.

\subsection{A fixed thin set of angles and precompact group topologies}
There is a useful refinement of the preceding reduction. Taking larger $b_j$
preserves \eqref{slow}, provided the later bases are chosen after the earlier ones.
Let $Q_j=\prod_{l\le j}(1+h_l)$, and require also
$\log B_{j+1}\ge j\log(2Q_{j+1})$. Consider the compact set $E$ of expansions
\eqref{expansion} in which the roots still follow \eqref{source} and each
nonroot digit is arbitrary in $\{0,\ldots,h_j\}$. Every such expansion has
nonzero digits at arbitrarily late roots, so $E$ consists entirely of irrationals.
Each angle determines its choices, so this continuous image of a product of
finite alphabets is a Cantor set. Both the branch witnesses and the support
of the common measure lie in $E$.

For $1/B_{j+1}\le r<1/B_j$ at most $Q_j$ arcs of length $r$ cover $E$,
by \eqref{tail}. Thus $\bdim E=0$. Even the test $H(S)\cap E\ne\varnothing$
is complete analytic relative to this family, by the same reduction.

An integer sequence is called a $TB$-sequence if it converges to zero in some
Hausdorff precompact group topology on $\Z$.

\begin{corollary}\label{cor:tb}
The class of $TB$-sequences is complete analytic in $\Z^\N$ and in $\seq$.
The same is true of the class of sequences for which $H(S)$ is uncountable.
Both lower bounds hold on the compact family of Theorem~\ref{main}.
\end{corollary}

\begin{proof}
By the criterion recalled in the
proof of \cite[Theorem~3.8]{BGM}, $S$ is a $TB$-sequence exactly when
$H(S)$ is infinite.
Indeed, an infinite subgroup of $\T$ separates the integers, and the associated
characters induce such a topology if they belong to $H(S)$. Conversely, the
characters of the compact completion separate the embedded integers and
belong, upon restriction, to $H(S)$, which therefore cannot be finite.
Infinitude is analytic by quantifying over a sequence of distinct elements
of $H(S)$. It agrees with membership in $\mathcal I$ on our compact family.
For the second assertion, $H(S)$ is an uncountable Borel set exactly
when it carries an atomless probability, by the perfect set theorem
\cite{Kec}. The relation $\nu(H(S))=1$ is Borel in $(S,\nu)$.
Indeed, integration of an indicator of a Borel rectangle in the product
of sequence space and the circle is Borel in these variables. The
monotone class theorem gives the same conclusion for the return relation.
Atomlessness is Borel as well. For each $j\ge1$ the probabilities with
an atom of mass at least $1/j$ form a closed set, by compactness of the
circle and the upper bound on closed sets under weak convergence.
Projection therefore gives analyticity. On our compact family both
infinitude and uncountability reduce to the branch test, since the only
alternatives are the trivial group and a group containing a Cantor set.
\end{proof}

The two predicates can differ outside this family. List in increasing
order the union of the rows $t j!$, $1\le t\le j+1$, $j\ge1$.
All rational points return. Conversely, the multiple estimate in
Section~\ref{code} gives $(j+1)\|j!x\|\to0$ for any returning $x$.
If $v_j$ is the nearest representative of $j!x$, the integer
$(j+1)v_j-v_{j+1}$ tends to zero, hence vanishes eventually.
Iterating yields $v_j=0$ for all large $j$. Thus the return group
is precisely $\mathbb Q/\Z$.

\section{Sharp dimensions under polynomial growth}\label{dimproof}
\subsection{Upper bounds and critical Hausdorff measure}
Let $n_k$ be strictly increasing positive integers with $n_k\le Ck^p$ for
some $p>1$, and write $\alpha=1-1/p$. We take $C\ge1$, increasing it to account for
finitely many exceptions. We prove the upper bounds in Theorem~\ref{dimension}
and also prove
\begin{equation}\label{critical}
 \mathcal H^\alpha(H(S))=0,\quad
 \mu(E_\mu)=1,\quad \mathcal H^\alpha(E_\mu)=0
\end{equation}
for a suitable Borel set $E_\mu$ for each rigidity probability $\mu$.
Here $\mathcal H^\alpha$ denotes Hausdorff measure.

The critical measure estimate requires a parameter in addition to
the frequency cutoff. We take repeated sums to gain a factor in the
number of distinct frequencies while controlling their largest size.

For integers $K\ge4$ and $r\ge1$ let $A_K=\{n_k:\lfloor K/2\rfloor<k\le K\}$
and let $rA_K$ consist of all sums of $r$ elements of $A_K$ with repetitions
allowed. Count each distinct sum once. Ordering the elements of two finite
nonempty sets of integers gives $|A+B|\ge|A|+|B|-1$, by first increasing
the summand in $A$ and then the one in $B$. Hence $|rA_K|\ge rK/4$.
For
$$
            P_{K,r}(x)=\frac1{|rA_K|}\sum_{n\in rA_K} e(nx)
$$
Parseval gives $\int_{\T}|P_{K,r}|^2\,dx\le4/(rK)$, and the Lipschitz
constant is at most $2\pi CrK^p$. Partition the circle into equal arcs of
length between $1/(100CrK^p)$ and $1/(50CrK^p)$. On each arc meeting
$G_{K,r}=\{|P_{K,r}|\ge1/2\}$ the modulus is at least $1/4$. Thus
$G_{K,r}$ is covered by at most $C'K^{p-1}$ such arcs, with total
$\alpha$th power of the lengths at most $C''r^{-\alpha}$.
Indeed, if $M$ arcs are selected and their common length is $h$, then
$$
 \frac{Mh}{16}\le\frac4{rK},\quad
 Mh^\alpha\le \frac{64}{rK}(100CrK^p)^{1-\alpha}
             \lesssim_{C,p} r^{-\alpha},
$$
since $p(1-\alpha)=1$. Both constants are independent of $r,K$.

Let $E_{m,r}=\{x:\|n_kx\|\le1/(8r)\text{ for all }k\ge m\}$.
For $K>2m$ every summand has real part at least $\cos(\pi/4)$ on $E_{m,r}$,
so $E_{m,r}\subseteq G_{K,r}$. Taking $r=1$ gives
$\bdim E_{m,1}\le\alpha$, since the scales $K^{-p}$ have successive
ratios tending to one. Countable stability of packing dimension gives
$\pdim H(S)\le\alpha$. For each fixed $r$, letting $K$ tend to infinity gives
$\mathcal H^\alpha(E_{m,r})\le C''r^{-\alpha}$. The same bound holds for the
increasing union over $m$. This union contains $H(S)$ for every $r$, proving
the first part of \eqref{critical}.

For the measure assertion take $r_i=2^i$ and $K_i$ increasing so fast that
$$
          \sup_{k>K_i/2}\|e(n_k\cdot)-1\|_{L^2(\mu)}
                     \le 2^{-i}/r_i .
$$
Telescoping a product of $r_i$ characters and averaging over the distinct sums
gives $\|P_{K_i,r_i}-1\|_{L^2(\mu)}\le2^{-i}$. Hence
$\limsup_i G_{K_i,r_i}$ has full $\mu$-measure and zero
$\mathcal H^\alpha$-measure, by the summable covering costs.
More explicitly, the measures of $G_{K_i,r_i}^c$ are at most
$4\cdot 2^{-2i}$ by Chebyshev's inequality. Meanwhile the union of
the covers for $i\ge j$ has $\alpha$-cost at most
$C''\sum_{i\ge j}2^{-i\alpha}$, tending to zero. In particular the
arc estimate in Theorem~\ref{dimension} cannot hold at $s=\alpha$,
since it would force positive $\mathcal H^\alpha$-measure for every
set of full probability.

\subsection{Allocating the digits}
Fix $0<\alpha\le1$. We retain the forest and all the rows of
Section~\ref{code}. Enumerate the root $\mathsf r_i$ at index $2i-1$.
The $k$th nonroot vertex has index $2k$, where nonroot vertices are
ordered by the sum of their component index and distance to the root.
If this sum is $m$, the first ray already supplies $m-2$ earlier vertices,
so that $k\ge m-1\ge i$. The first binary tree supplies at least
$2^{m-3}$ earlier vertices when $m\ge4$. Hence $i$ and the distance
to the root are $O(\log(2+k))$. In particular parents precede children.

In component $i$ take
$$
 H_i=2^{(i+1)^3},\quad M_i=\lfloor H_i/(4i^2)\rfloor,\quad
 D'_j=D_j/H_i .
$$
Then \eqref{choices} holds. With the parent factor interpreted as one for a
root, take
\begin{equation}\label{basechoice}
 b_j=100(j+1)^2 j!\, i h_j D'_j D'_{\operatorname{par}(j)}
    2^{\lceil(\alpha^{-1}-1)\log h_j+(j+1)^{5/2}\rceil}.
\end{equation}
Since parent and child belong to the same component, all divisibilities
in Section~\ref{code} hold. Define
$$
        S_J=\sum_{j\le J}\log h_j,\quad L_J=\log B_{J+1}.
$$
For a nonroot vertex indexed by $j\le J$ we have
$\log h_j=(i+1)^3+\log h'_j=O(\log^3(2+J))$ by the enumeration.
The roots contribute $\sum_{2i-1\le J}(i+1)^3=J^4/64+O(J^3)$.
The term $(j+1)^{5/2}$ in the base has lower total order than the root
contribution, but its partial sums dominate the cost of a single new base.
We will need both comparisons when counting common tests. By \eqref{basechoice},
\begin{equation}\label{budget}
 \frac{S_J}{J^4}\longrightarrow\frac1{64},\quad
 L_J=\alpha^{-1}S_J+\sum_{j\le J}(j+1)^{5/2}+O(J^2\log(2+J)).
\end{equation}
Indeed the factors $D'_j$ are at most $20(j+1)$, and the factorials
contribute at most $O(J^2\log(2+J))$ to the logarithm.

\subsection{Counting common tests}
This time include in $U$, besides $U_0$, all the nonzero integers
\begin{equation}\label{filling}
        \sum_{j=\lceil\sqrt J\rceil}^J t_j B_j,\quad
        0\le t_j\le \left\lfloor\frac{b_j}{h_j(j+1)^2}\right\rfloor,
        \quad t_j\in\Z,\quad J\ge1 .
\end{equation}
On both kinds of digit expansions in Section~\ref{paths},
$\|t_j B_j x\|\le 2/(j+1)^2$ by \eqref{digit} and $a_j\le h_j$.
The tail sum from $\lceil\sqrt J\rceil$ tends to zero, uniformly in all
the choices. This verifies the hypotheses on additional tests for
\eqref{move}. The sparse deletions can now be made exactly as before.

For fixed $J$ the integers in \eqref{filling} are distinct and less than
$B_{J+1}$, by uniqueness of the finite expansion with radices $b_j$.
Writing $K_J=|U\cap[1,B_{J+1})|$, we get
$$
          \log K_J\ge L_J-S_J-O_\alpha(J^2+J\log(2+J)).
$$
In fact each position gives at least $b_j/(h_j(j+1)^2)$ choices,
the omitted positions cost at most $O_\alpha(J^2)$ in the logarithm
by \eqref{budget}, and deleting zero costs at most one.
Since $L_{J+1}-L_J=O_\alpha(J^3)$, we obtain
$$
 \log K_J-(1-\alpha)L_{J+1}
       \ge\alpha\sum_{j\le J}(j+1)^{5/2}-O_\alpha(J^3)>0
$$
for large $J$. If $B_{J+1}\le n_k<B_{J+2}$, then $k\ge K_J$.
When $\alpha<1$ this gives $n_k\le k^{1/(1-\alpha)}$.
When $\alpha=1$, $\log K_J$ grows at least as a positive constant
times $J^{7/2}$, whereas $L_{J+1}=O(J^4)$, giving $\log n_k=o(k)$.

\subsection{Dimensions of the two measures}
Give the digits $Z_i$ on a fixed branch independent uniform distributions as
on the rays. For either construction a prefix through index $J$ determines
every $Z_i$ with $2i-1\le J$ by \eqref{source}. Its probability is thus at most
$\prod_{2i-1\le J}M_i^{-1}$, with
$$
       \sum_{2i-1\le J}\log M_i
       \ge S_J-O(J\log^3(2+J)).
$$
Here we used $M_i\ge H_i/(8i^2)$ and the nonroot estimate above.
The left side divided by $L_{J+1}$ tends to $\alpha$ by \eqref{budget}.
The starting points of distinct prefixes are distinct multiples of
$1/B_{J+1}$. Each remaining tail is less than $1/B_{J+1}$ by \eqref{tail}.
An arc $I$ with $B_{J+2}^{-1}\le |I|<B_{J+1}^{-1}$ therefore meets at most
three prefixes. For every $0<s<\alpha$ its mass is at most
$3B_{J+2}^{-s}\le3|I|^s$ for all sufficiently large $J$.
Increasing the constant covers the remaining scales.

Applying this estimate to any countable cover gives the lower dimension
bound for the branch and for each Borel set of full $\mu$-measure.
The upper bounds proved above, or the ambient dimension for $\alpha=1$,
complete the proof of Theorem~\ref{dimension}.

\section{Approximate returns without rigidity}\label{nearproof}
\subsection{A short counterexample}
First let $M_j$ be the product of the first $j$ odd positive integers. Form the
increasing sequence of pairs
$$
                    (M_j-1)/2,\quad (M_j+1)/2
$$
starting with $j=2$. For every odd $q$, eventually $q\mid M_j$.
At $x=2/q$ the two products modulo one are $-1/q$ and $1/q$. Thus every
$\Gamma_\epsilon$ is infinite. If $\tau$ is a rigidity probability,
the two characters tend to one in $L^2(\tau)$, so their quotient $e(x)$
equals one almost everywhere. This gives $\tau=\delta_0$.
The obstruction is precisely a fixed difference of the kind used
in \cite[Proposition~3.11]{BGM}. To prove Theorem~\ref{near} we replace
the two terms by a large finite block. Its average cosine will detect the
failure of rigidity even though all bounded signed relations disappear
from sufficiently late blocks.

\subsection{Finite sets of frequencies}
For every sufficiently large integer $a$, let $m=a^{10}$ and $L=2^{a^4}$.
There are integers $r_1,\ldots,r_m$ of modulus less than $L$ satisfying
\begin{equation}\label{short}
 \sum_{i=1}^m c_i r_i\ne0
   \quad\text{whenever }c_i\in\Z,\quad 0<\sum_{i=1}^m|c_i|\le a
\end{equation}
and
\begin{equation}\label{random}
  \sup_{t\in\T}\left|\frac1m\sum_{i=1}^m e(r_i t)-F_L(t)\right|\le1/a,
  \quad F_L(t)=\left|\frac1L\sum_{l=1}^L e(lt)\right|^2 .
\end{equation}
Indeed let $r_i=U_i-V_i$ with all $2m$ variables independent and uniform on
$\{1,\ldots,L\}$. For each vector in \eqref{short}, conditioning on all but
one $r_i$ with nonzero coefficient bounds the failure probability by $1/L$.
Each vector is the sum of $a$ signed coordinate vectors or zeros. Hence the
probability of any such failure is at most $(2m+1)^a/L=o(1)$.

The expectation of $e(r_it)$ is $F_L(t)$. For a centered real variable $Y$
of modulus at most two, convexity gives
$\E\exp(uY)\le\cosh(2u)\le\exp(2u^2)$. Applying this to each centered real
and imaginary part, using independence and optimizing the exponential Markov
bound, gives a failure probability at most $4\exp(-c m/a^2)$ for error $1/(2a)$
at a fixed point. The difference in \eqref{random} is Lipschitz with constant
at most $4\pi L$. A grid of $\lceil16\pi aL\rceil$ points suffices, and
$aL\exp(-c m/a^2)\to0$. This proves existence. In all, the probability that either requirement fails is bounded by
$$
 (2m+1)^a/L+4\lceil16\pi aL\rceil\exp(-cm/a^2)=o(1),
$$
because $a\log(2m+1)=o(a^4)$ and $m/a^2=a^8$. In particular no
$r_i$ vanishes and their absolute values are distinct.

\subsection{The sequence and its short sums}
Take the nondecreasing lower envelope of the given $\omega$.
Choose a nondecreasing sequence of sufficiently large integers $a_j\to\infty$
with $a_{j+1}\le a_j+1$ such that eventually
\begin{equation}\label{ratio}
             2^{a_j^8+(a_j+1)^4+3}\le\omega(j).
\end{equation}
One can wait at each integer until the bound for the next is available.
Write $m_j=a_j^{10}$, $L_j=2^{a_j^4}$, and take $b_1=3$,
$b_{j+1}=b_j+a_j^8$ and $B_j=2^{b_j}$, independently of the earlier bases.
Choose $r_{j,i}$ as in \eqref{short} and \eqref{random} for $a=a_j$.
Start the sequence with $1$ and follow it by the blocks
$$
             \{|1+B_jr_{j,i}|:1\le i\le m_j\}
$$
in increasing order. The terms in a block are distinct. The blocks are
separated since their terms lie between $B_j-1$ and $1+B_jL_j$ and
$B_{j+1}/(B_jL_j)\to\infty$. For $n_k$ in block $j$ we have $k\ge j$
and
$$
 \frac{n_{k+1}}{n_k}
      \le\frac{1+B_{j+1}L_{j+1}}{B_j-1}
      \le 4\cdot 2^{a_j^8+(a_j+1)^4}.
$$
This proves the ratio bound. Also
$$
    \frac{\log n_k}{k}\le
    \frac{1+b_1+\sum_{i<j} a_i^8+a_j^4}{1+\sum_{i<j} a_i^{10}}
          \longrightarrow0 ,
$$
since $a_i^{-2}\to0$ and $a_j^4=o(a_{j-1}^{10})$.

For each fixed $r$, every nontrivial signed sum of at most $r$ sufficiently
late terms escapes every bounded interval, after equal terms have been collected.
In fact, if the last block with nonzero coefficients is $j$, absorb the signs
from the absolute values into the coefficients. By \eqref{short} its contribution
has modulus at least $B_j-r$. Earlier terms contribute at most
$r(1+B_{j-1}L_{j-1})=o(B_j)$.
This gives nullpotence by the criterion of Ruzsa and Zelenyuk--Protasov
recalled in \cite[Section~1c]{BGM}.

For clarity, the sufficient part of that criterion has the following direct proof.
Let $A_m=\{0\}\cup\{\pm n_k:k\ge m\}$. For an increasing sequence $s$ of positive
integers define
$$
                    U_s=\bigcup_{r\ge1}(A_{s_1}+\cdots+A_{s_r}).
$$
The $U_s$ are symmetric, directed downwards under inclusion by taking coordinate
maxima, and $U_t+U_t\subset U_s$ for $t_j=s_{2j}$. Each $y\in U_s$ belongs to
some sum of length $r$, so $y+U_{(s_{r+j})_{j\ge1}}\subset U_s$.
Their translates therefore give a group topology. Fix $z\in\Z\setminus\{0\}$.
Suppose $s_1,\ldots,s_{r-1}$ have been chosen to exclude $z$ from the preceding
sum, where the empty sum is $\{0\}$. If no $s_r$ worked, we could represent
$z$ with the last nonzero summand arbitrarily late. On passing to a subsequence
each position either stays fixed or has index tending to infinity with fixed
sign. Subtract the fixed terms. The remaining terms represent a fixed nonzero
integer, since otherwise the preceding sum would contain $z$. This contradicts
the short sum property. Thus some $U_s$ excludes $z$, giving Hausdorffness.
Since $A_{s_1}\subset U_s$, the sequence converges to zero in this topology.

\subsection{A Fourier obstruction and a full-dimensional set}
At every $x\in\T$, \eqref{random} gives
\begin{equation}\label{cos}
 \begin{aligned}
 \frac1{m_j}\sum_{i=1}^{m_j}
      \cos(2\pi|1+B_jr_{j,i}|x)
   &= F_{L_j}(B_jx)\cos(2\pi x)+O(1/a_j)\\
   &\le \max\{\cos(2\pi x),0\}+1/a_j .
 \end{aligned}
\end{equation}
We used that $F_{L_j}$ lies in $[0,1]$. The largest deficit in the $j$th block is at least the average deficit.
Thus integrating the final bound gives
$$
 \max_{1\le i\le m_j}
 \left(1-\operatorname{Re}\widehat\tau(|1+B_jr_{j,i}|)\right)
 \ge\int_{\T}\min\{1-\cos(2\pi x),1\}\,d\tau(x)-1/a_j .
$$
Letting $j$ tend to infinity proves \eqref{negative}. Since the integrand on the right of \eqref{negative} vanishes
only at zero, no probability other than $\delta_0$ is a rigidity measure.

In the binary expansion of $x$ fix the positions from $b_j+1$ through
$b_j+a_j^4+a_j$ to be zero for each $j$. On the compact set of all such
expansions,
$$
       \|B_jx\|\le 2^{-a_j^4-a_j},\quad
       \left|\,|e(|1+B_jr_{j,i}|x)-1|-|e(x)-1|\,\right|\le 2\pi 2^{-a_j}.
$$
For a given $\epsilon$, take $J$ so large that the latter bound is less than
$\epsilon/4$ for $j\ge J$. Fix sufficiently many initial digits to zero so
that $|e(x)-1|$ and all the errors in the earlier blocks are less than
$\epsilon/4$. This gives \eqref{approx}.

The proportion of fixed digits up to position $N$ tends to zero. For completed
blocks this follows from $(a_j^4+a_j)/a_j^8\to0$. A partial block adds at most
$a_j^4+a_j=o(b_j)$ since $a_j\le a_{j-1}+1$. Give the free digits the
independent fair distribution. Each arc of length $2^{-N}$ has mass at most
$3\cdot2^{-N+o(N)}$, proving that the set has Hausdorff dimension one.
For this continuous probability the unitary operator of multiplication by
$e(x)$ has no nonzero fixed vector. Its constant unit vector satisfies the
bound in \eqref{approx}. As $\epsilon$ is arbitrary, $S$ is non-Kazhdan.
This proves Theorem~\ref{near}.

\subsection{The obstruction from bounded ratios}
Finally suppose that $n_{k+1}/n_k\le C$ eventually. Choose
$0<\eta<1/(2(C+1))$ and set $\epsilon=2\sin(\pi\eta)$.
A point in $\Gamma_\epsilon$ satisfies $\|n_kx\|\le\eta$ for all $k$ beyond
some $k_0$. Each arc in this condition at level $k$ has length $2\eta/n_k$,
less than the gap $(1-2\eta)/n_{k+1}$ at the next level.
Thus each initial arc admits at most one infinite chain of successive
intersections. Since the diameters tend to zero, it contains at most one
point satisfying all later conditions. Taking the union over $k_0$ proves
countability. In particular the diverging upper envelope for the ratios in
Theorem~\ref{near} cannot be replaced by a constant.

\Needspace{9\baselineskip}
\medskip
\noindent\textbf{AI disclosure.} Codex assisted in developing, checking and writing
the arguments in this research draft. The author takes full responsibility for its contents.

\end{document}